\documentclass{amsart}
\usepackage[a4paper,margin=1.02in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,booktabs,microtype,xcolor,xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Binary Word Frequencies in Moving Intervals for Signed Prime Lambert Sums},pdfauthor={C. M. Hong}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathsf H}

\newcommand{\ind}{\mathbf 1}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\ee}{\varepsilon}
\title[Binary word frequencies in moving intervals]{Binary Word Frequencies in Moving Intervals\\for Signed Prime Lambert Sums}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{21 December 2026}
\begin{document}
\begin{abstract}
We study binary word frequencies in $\sum_p\varepsilon_p/(2^p-1)$
for arbitrary signs on the primes. For windows of $H\le X$ starts
beginning at $X$ with $\log(X/H)=o(\log\log\log X)$, we give a
quantitative bound on the absolute error that tends to zero uniformly
over all words and signs. For each choice of signs, at almost all
starts in $[X,2X)$ the frequencies approach their expected values
simultaneously for every window length from any lower cutoff tending
to infinity up to $X$. The proof adapts Ringer's entropy argument.
Appendices give a first-moment proof of the periodic prime-weight
criterion of twinheterodox and a frequency estimate after sparse
random changes of signs.
\end{abstract}
\maketitle
\section{Frequencies in moving intervals}\label{entropy}
For each choice of signs on the primes, consider
\[
 S_\varepsilon=\sum_{p\ {\rm prime}}\frac{\varepsilon_p}{2^p-1},
 \qquad \varepsilon_p\in\{-1,1\}.
\]
Write $S$ for the all-positive sum. A start $m$ refers to digits
$m+1,m+2,\ldots$ of the fractional part, using terminating zeros at dyadic
points. For a word $w$ of length $k$ and binary value $a$, write
\[
 A_w(X,H)=\#\{X\le m<X+H:\ \{2^m S_\varepsilon\}
                       \in[a2^{-k},(a+1)2^{-k})\}.
\]
Starts and window lengths are integers, and overlaps count. Logarithms
are natural unless a base is shown.

Write $P_\varepsilon(X,H;w)=A_w(X,H)/H$ for the frequency of $w$.
Set $F(n)=\sum_{p\mid n}\varepsilon_p$, so that
$S_\varepsilon=\sum_{n\ge1}2^{-n}F(n)$ by geometric expansion.
For positive signs, $F(n)=\omega(n)$ counts distinct prime factors.

Erd\H{o}s \cite[p.~66]{E48} asked whether $S$ is irrational.
Tao and Ter\"av\"ainen \cite[Theorem~1.3]{TT} proved this using a
correlation estimate for multiplicative functions. The signed result
appears in \cite[Theorem~1(i)]{signed}. Ringer \cite[Theorem~7.3]{R}
proved binary normality in the additive setting that includes these sums.
Hong \cite{det} gives a determinant proof of signed irrationality.
The counting arguments in \cite{crt} locate binary words in short
intervals. A lower bound for the number of occurrences in an interval
can still allow the frequency there to tend to zero.

We ask when the frequency approaches $2^{-|w|}$. We adapt the shared offsets and Poisson
counts of Ringer \cite[Appendices F.1 and F.8]{R}, keeping track of
the dependence of the entropy deficit on the window length. First we
transfer entropy to a prescribed interval. We then control a range of
lengths at once by a maximal inequality.
Appendix~A gives an alternative proof of the periodic prime-weight
criterion of \cite{base}. Appendix~B treats a different number obtained
by sparsely resampling the signs. Neither appendix is needed for the
frequency estimates.

Set
\[
 L=\log X,\quad \lambda=\log L,\quad v=\log\lambda,\quad
 A=20\log v+\log(X/H),\quad B=1+\log(v/A).
\]

\begin{theorem}[Uniform moving intervals]\label{main}
For all sufficiently large integers $X$ and all integers $1\le H\le X$
with $A\le v/100$, we have
\[
 \sup_{\ee,w}|P_\ee(X,H;w)-2^{-|w|}|
             \ll \sqrt{AB/v}.
\]
All constants are absolute. In particular if $\log(X/H)=o(v)$
the error tends to zero with no exceptional starts.
\end{theorem}

For example $H=\lceil X\exp(-v^{2/3})\rceil$ gives an absolute
error $O(v^{-1/6}\sqrt{\log v})$. Taking $H=X$ and decomposing
a prefix into dyadic intervals gives the usual definition of normality.

The rate is asymptotic. For instance, even $v^{-1/4}$ reaches
$1/10$ only at $v=10^4$, before any implied constant.
\section{A quantitative entropy estimate}\label{estimate}
We use Shannon entropy in bits and write $\HH(Y\mid s)$ for the
average of the conditional entropies over the residue $s$. The
proof first constructs many correlated starting points. A prime
exchange makes most unknown contributions common to several rows.
The remaining isolated positions yield blocks of nearly uniform
digits. The final step transfers their entropy to ordinary word
frequencies.

\subsection{Products of primes in narrow intervals}
Put
\[
 \tau=e^{-2A},\quad y_0=e^{20A},\quad y=\exp(Av/B),\quad
 \ell=r=\lceil v^2\rceil,\quad T=\exp(e^{4A}).
\]
Partition $(y_0,y]$ into bins of logarithmic width $\tau$, truncating
the last bin. Discard bins containing fewer than $2r$ primes.
Write $\mathcal B$ for the union of primes in retained bins and set
$\theta=\prod_{p\in\mathcal B}(1-1/p)$. There are at most
$1+v^2 e^{2A}$ bins. The discarded primes have reciprocal sum
$O(rv^2 e^{2A}/y_0)=o(1)$, so Mertens' product theorem gives
\begin{equation}\label{theta}
 \theta=(1+o(1))\frac{\log y_0}{\log y}
        =(20+o(1))B/v.
\end{equation}
All asymptotic estimates are uniform in the stated range. In
particular $v/B\to\infty$.

Form a family of squarefree labels by choosing exactly $r$ primes
in each retained bin and multiplying all the chosen primes. Distinct
choices give distinct labels. Every label satisfies
\[
 \log d\le r(1+v^2 e^{2A})\log y\le e^{3A}
\]
for large $X$, since $A\ge20\log v$. Partition the logarithms of
the labels into half-open intervals $[i\tau,(i+1)\tau)$, $i\in\Z$.
Take a most populated interval, put $D=e^{i\tau}$ for its left
endpoint in the original scale, and call its labels $\cD$.
Put $M=|\cD|$. Let $\cD^+$ include also the labels in the two
neighboring intervals, so $|\cD^+|\le3M$. Replacing a single prime
of a label in $\cD$ by an unused prime of the same bin gives a
label in $\cD^+$.

Choose an integer $n$ uniformly in $[DX,D(X+H))$. Set
\[
 Q=\Big(\prod_{p\le y}p\Big)^2,\qquad s=n\bmod Q,\qquad
 m_d=\lfloor n/d\rfloor,\qquad t(d,j)=dj-(s\bmod d).
\]
Then $d(m_d+j)=n+t(d,j)$. In particular $t(d,j)>0$ for $j\ge1$.
As $\log Q\le 2y\log y=\exp(O(v^2))=o(L)$ and
$H=X^{1-o(1)}$, the law of $s$ is within $O(Q/(DH))\ll X^{-1/2}$
in total variation of uniform. Given $s$, divisibility of
$m_d+j$ by any $p\le y$ is known, since $dp\mid Q$. For $p>y$,
divisibility is equivalent to $p\mid n+t(d,j)$.
Under uniform $s$ the values $m_d\bmod p$, $p\le y$, are mutually
independent and uniform for each fixed $d$, as
$\prod_{p\le y}p$ divides $Q/d$.

\begin{lemma}[Exchanges and unique offsets]\label{swap}
Let $R_s$ be the set of distinct offsets $t(d,j)$ for $d\in\cD$,
$1\le j\le 2\ell$. Then
\[
 \E|R_s|\ll M\ell B/v .
\]
Call a site free if $m_d+j$ is divisible by no prime of $\mathcal B$.
Its offset occurs only once in this array. In any $g$ consecutive
positions of a row, where $g=\lfloor(\log_2\lambda)/4\rfloor$,
the probability of no free site is $O(A/v)$.
\end{lemma}
\begin{proof}
If another label $d'$ gives the same offset then
$d'/\gcd(d,d')\mid m_d+j$. For distinct labels this quotient
contains a prime from $\mathcal B$ since all labels have the same
number of prime factors. This proves uniqueness at free sites.

For each $d$ the probability that no prime of $\mathcal B$ outside
$d$ divides $m_d+j$ is at most
\[
 \theta\prod_{p\mid d}(1-1/p)^{-1}+O(X^{-1/2})\ll B/v,
\]
since $\sum_{p\mid d}1/p\le r(1+v^2e^{2A})/y_0=o(1)$.
Otherwise choose such a divisor $q$. For each of the $r$ primes
$p\mid d$ in its bin, $d'=dq/p$ is a label of $\cD^+$ dividing
$n+t(d,j)$. Hence
\[
 j'=\frac{n+t(d,j)}{d'}-\lfloor n/d'\rfloor
\]
is a positive integer at most $2\ell e^\tau+1\le3\ell$,
and $t(d',j')=t(d,j)$. Every offset admitting an exchange thus
occurs in at least $r+1$ distinct rows of the enlarged array. This
array has at most $9M\ell$ sites. Charge its distinct exchanged
offsets at most $9M\ell/(r+1)$ in total, and charge all other offsets
by the expected number of sites admitting no exchange. This proves
the first assertion.

For the last assertion first take uniform $s$. Each $p\in\mathcal B$
exceeds $g$ and hits at most one of the $g$ positions, each with
probability $1/p$. Across primes these hit vectors are independent.
Replacing each vector by $g$ independent Bernoulli variables of
mean $1/p$ costs $O(g^2/p^2)$ in total variation, by comparing
the probabilities of zero, one and multiple hits. The new free
indicators are independent with success probability $\theta$.
The desired probability is at most
\[
 (1-\theta)^g+O(g^2/y_0+X^{-1/2})\ll A/v
\]
by \eqref{theta}, $g\ge v/3$ and $e^{-B}=A/(ev)$.
\end{proof}

\subsection{An independent model and the cost of the omitted primes}
For large $X$ we have $y<T$, $2\ell\exp(e^{3A})<T$ and
$\log T=e^{4A}\le\lambda^{1/25}$. In particular $T=L^{o(1)}$.
Use the band $\cP=\{p:T^{10}<p\le X^{1/T^6}\}$.
For $1\le t\le J=\lfloor T\rfloor$ count prime divisors of $n+t$
in $\cP$ separately by sign, writing the counts $Z_{t,+},Z_{t,-}$.
Put $\mu_\pm=\sum_{p\in\cP:\ee_p=\pm1}1/p$. By Mertens' estimate
$\mu_++\mu_-=\lambda+O(\log T)$, so the larger mean is at least
$\lambda/3$.

\begin{lemma}\label{model}
Given any $s$, the joint law of the counts is within $O(T^{-8})$
in total variation of independent Poisson variables with these means.
\end{lemma}
\begin{proof}
We include the argument for this range of parameters, following
\cite[Lemma F.6]{R}. First use independent uniform residues in place
of $n\bmod p$ for $p\in\cP$. A prime can hit only one offset.
For a subset $C$ of the events $p\mid n+t$, the probability that
all its events hold differs in the two models by $O(Q/(DH))$:
it is zero in both if a prime occurs twice, and otherwise this
counts one class along the progression given $s$. Summed over all
subsets of size at most $u=\lceil T^3\rceil$ the error is
\[
 O\big((1+JX^{1/T^6})^u Q/(DH)\big)=X^{-1+o(1)}.
\]

For any function $f$ on sets of hits with values in $[0,1]$ write
$f(E)=\sum_{C\subseteq E}c_C$ by subset inversion, with
$|c_C|\le 2^{|C|}$. Truncating to $|C|<u$ costs pointwise at most
$(1+3^u)\binom{|E|}{u}$, since when $|E|\ge u$ every smaller
subset lies in a subset of size $u$. In the independent residue
model the expectation of the binomial coefficient is bounded by
$(2T\lambda)^u/u!$, by summing over distinct primes. The same
bound plus $X^{-1+o(1)}$ holds for the actual hits. Since
$3^u=X^{o(1)}$ and $T\gg\lambda^2$, the truncations and comparison
of the retained terms together cost $o(T^{-8})$.

At each prime the independent residue model has a single uniform
hit with probability $J/p$ and otherwise none. Replacing this by
independent $\Pois(1/p)$ counts costs $O((J/p)^2)$ by comparing
the totals and the conditional location of a single hit. Summing
over $p>T^{10}$ gives $O(T^{-8})$. Grouping by site and sign
finishes the proof.
\end{proof}

Let $W_t$ be the signed count of prime divisors of $n+t$ above $y$
and outside $\cP$. Uniformly in $s,t$,
\[
 \E(|W_t|\mid s)\ll 1+\log T.
\]
Indeed each omitted prime $p\le\sqrt X$ contributes at most
$1/p+O(Q/(DH))$ in expectation. The omitted ranges up to $\sqrt X$
have reciprocal mass $O(1+\log T)$, and $n+t<X^{3/2}$ has at most
two larger prime factors.

For a discrete law $(p_i)$ write $\HH=-\sum_i p_i\log_2 p_i$
for entropy in bits, taking $0\log_2 0=0$. Its maximum on $n$
points is $\log_2 n$. We use the
chain rule, subadditivity and the fact that conditioning cannot
increase entropy on average. An integer variable of mean
absolute value $a$ has entropy $O(1+\log(1+a))$, by recording
its sign and comparing the absolute value to the geometric law
of mean $a$. In particular each omitted count costs $O(A)$ bits.
Conditional entropy hereafter averages over $s$. With
$W=(W_t:t\in R_s)$, subadditivity and Lemma~\ref{swap} give
\begin{equation}\label{cost}
 \HH(W\mid s)\ll A\,\E|R_s|\ll M\ell\,\Delta,
 \qquad \Delta=AB/v .
\end{equation}
This estimate does not require independence of $W$ from the band.

\subsection{Reading blocks by reduction modulo powers of two}
Let $C_{d,j}$ be the contribution of primes up to $y$, determined
by $s$. Form the vector $V$ with entries
\[
 V_d=\left\lfloor\sum_{j=1}^{2\ell}
   2^{\ell-j}\big(C_{d,j}+Z_{t(d,j),+}-Z_{t(d,j),-}\big)
                         \right\rfloor\bmod 2^\ell .
\]
Use least nonnegative residues. Write $V^*$ for the same vector
with the independent Poisson counts of Lemma~\ref{model}, keeping
the law of $s$ unchanged.

\begin{lemma}\label{bits}
$\HH(V^*\mid s)\ge M\ell(1-O(A/v))$.
\end{lemma}
\begin{proof}
Let $g=\lfloor(\log_2\lambda)/4\rfloor$. In a fixed row list the
free positions in $[1,\ell]$ as $j_1<\cdots<j_b$, with $j_0=0$.
At $j_i$ retain the last
$h_i=\min(g,j_i-j_{i-1})$ bits ending at that position, where the
most significant bit is numbered one. These groups are disjoint.
A position $a\le\ell-g+1$ is covered if there is a free position
in $[a,a+g-1]$, by taking the first such position. By
Lemma~\ref{swap} the expected number of uncovered positions
per row is
\[
 O(g+\ell A/v)=O(\ell A/v).
\]

For example, with $\ell=8$, $g=3$ and free positions $3,7$,
we keep positions $1,2,3$ and $5,6,7$. The group ending at
position $7$ is read first. Its carry is determined by the terms
to its right. The unrevealed count at position $3$ contributes
a multiple of $2^{7-3}$, which vanishes modulo $8$.

Fix $s$. Reveal all model counts except those of the more frequent
sign (larger mean $\mu$) at the listed positions in all rows.
The unrevealed variables are independent and each occurs in just
one row by Lemma~\ref{swap}. Read the groups of each row from
right to left. After revealing the counts at the later listed
positions, the group ending at $j_i$ is a known translate of
\[
                \pm\Pois(\mu)\pmod {2^{h_i}} .
\]
Indeed this group equals $\lfloor V_d^*/2^{\ell-j_i}\rfloor$
modulo $2^{h_i}$. Contributions of all earlier unrevealed positions
are multiples of $2^{h_i}$ after the division. All fractional
terms, including their carry, are known at this stage. The outer
reduction modulo $2^\ell$ has no effect on the group.

For $2\le m\le 2^g$ the largest atom of $\Pois(\mu)\bmod m$ is at most
\[
 \frac1m\left(1+\sum_{a=1}^{m-1}
      \exp\{-\mu(1-\cos(2\pi a/m))\}\right)
 \le \frac{1+O(e^{-c\sqrt\lambda})}{m}
\]
by finite Fourier inversion, $\mu\ge\lambda/3$ and
$m\le\lambda^{1/4}$. Its entropy is at least $\log_2 m-O(e^{-c\sqrt\lambda})$.
In the entropy chain rule, conditioning on later counts can only
decrease the entropy compared with conditioning on their output
groups, which those counts and the initial revelations determine.
We may therefore sum these lower bounds over every retained group.
Averaging the coverage estimate proves the claim.
\end{proof}

\subsection{From entropy to word frequencies}\label{transfer}
\noindent\textit{Proof of Theorem~\ref{main}.}
Let $Y_d$ be the actual word of length $\ell$ after $m_d$ digits,
viewed as an integer, and $Y=(Y_d)_{d\in\cD}$. We claim
\begin{equation}\label{high}
              \HH(Y\mid s)\ge M\ell(1-O(\Delta)).
\end{equation}
First, two laws on a set of size at most $2^a$ at total variation
distance $\delta$ have entropies differing by at most $1+a\delta$.
Couple them with mismatch probability $\delta$ and record the
mismatch bit and, if needed, the missing value.
Lemma~\ref{model} therefore transfers Lemma~\ref{bits} to $V$
at a cost of $1+O(M\ell T^{-8})$.

Let $U_d$ denote the truncated word with $W_{t(d,j)}$ added back
into each coefficient before flooring. Given $U$ and $W$ and $s$,
there are at most two possibilities for $V_d$ per row, since
$\lfloor a+b\rfloor-\lfloor a\rfloor-\lfloor b\rfloor\in\{0,1\}$
even for signed inputs. Thus
$\HH(V\mid s)\le\HH(U\mid s)+\HH(W\mid s)+M$.
For the truncation from the true word put
\[
 B_d=\sum_{j>2\ell}2^{\ell-j}F(m_d+j).
\]
The identity $2^{m_d}S_\ee\equiv\sum_{j\ge1}2^{-j}F(m_d+j)\pmod1$
implies that $Y_d$ determines $U_d$ up to three possibilities if
$|B_d|<1$. Each value of $m_d$ has mass $O(1/H)$, and
$m_d\le 3X$. Since $\sum_{n\le4X}\omega(n)\ll X\lambda$,
for $j\le X$ we have $\E |F(m_d+j)|\ll\lambda X/H$.
For $j>X$ use $|F(m_d+j)|\le\log_2(3X+j)$. Hence
$\E |B_d|\ll2^{-\ell}\lambda X/H+2^{\ell-X}\log X=o(1/\ell)$.
Recording the bad-tail flag per row, and the full truncated word
when bad, costs $O(M)$ bits in expectation including the good
three-way choices. Combining these bounds with \eqref{cost}
proves \eqref{high}.

This already proves irrationality for every choice of signs. With $H=X$,
$\Delta\to0$. If $S_\ee$ had denominator $q$, each row could
take at most $q$ values. We would have
$\HH(Y\mid s)\le M\log_2 q$, contradicting \eqref{high} as
$\ell\to\infty$. To obtain normality we use the full strength
of the lower bound.

Since $\HH(Y\mid s)\le\sum_d\HH(Y_d)$, some row has
$\HH(Y_d)\ge\ell(1-O(\Delta))$. Fix that row. For an integer
$1\le k\le\lceil\log_2 v\rceil$ split its word into
$b=\lfloor\ell/k\rfloor$ successive blocks of length $k$ and a
remainder. Let $\nu$ be the law of a uniformly chosen one of
the $b$ blocks. Concavity and subadditivity give
\[
 b\HH(\nu)\ge\HH(Y_d)-(\ell-bk),\qquad
 k-\HH(\nu)\ll k\Delta.
\]
For a single word put $p=\nu(w)$ and $q=2^{-k}$. Grouping all
other outcomes together decreases relative entropy, so in natural
units
\[
 \frac{(p-q)^2}{2\max(p,q)}\le
 p\log(p/q)+(1-p)\log((1-p)/(1-q))
 \le (\log 2)(k-\HH(\nu)).
\]
The first inequality follows by integrating the second derivative
$1/(t(1-t))$ between $p$ and $q$ and extending to the endpoints.
Solving for the difference gives
\[
 |p-q|\ll \sqrt{k2^{-k}\Delta}+k\Delta.
\]
For $k\le k_0=\lceil\log_2(1/\Delta)\rceil\le\lceil\log_2 v\rceil$
this is $O(\sqrt{\Delta})$.

It remains to transport the sampled start to the requested interval.
The law of $\lfloor n/d\rfloor$ differs by $O(\tau+1/H)$ in
total variation from the uniform law on the $H$ integers starting
at $\lfloor DX/d\rfloor$. Indeed its support has size
$DH/d+O(1)$ and all but at most two endpoint masses are
$d/(DH+O(1))$, with $1\le d/D<e^\tau$. The initial position
differs from $X$ by $O(\tau X+1)$. Shifting by any of the block
offsets costs at most $\ell/H$ more for the uniform law. Thus
the total cost is
\[
 O(\tau X/H+\ell/H)=O(e^{-A}+\ell/H)=o(\sqrt\Delta).
\]
For longer words their $k_0$-prefix has model mass
$2^{-k_0}\le\Delta$ and actual mass at most
$\Delta+O(\sqrt{\Delta})$. These upper bounds also hold for the
longer words themselves. This proves Theorem~\ref{main}. \hfill$\square$

\begin{corollary}[Binary normality]\label{normal}
Each $S_\ee$ is normal in base two. For a fixed word $w$, its
frequency among the first $N$ starts differs from $2^{-|w|}$ by
$O((\log v_N)/\sqrt{v_N})$, where $v_N=\log\log\log N$.
\end{corollary}
\begin{proof}
With $H=X$ the bound is $O((\log v)/\sqrt v)$. Repeatedly halve
$N$, rounding down, to partition into intervals $[X,2X)$, losing
at most one position per step. Stop when the remaining prefix has
length at most $2\sqrt N$. On the retained intervals
$v=v_N+o(1)$ uniformly, and the discarded fraction is $O(N^{-1/2})$.
\end{proof}
\section{Quantitative frequencies at almost all starts}\label{almost}
Retain the notation of Section~\ref{entropy}.
\begin{theorem}[Almost all starts]\label{typical}
Fix any signs. Suppose $A\le v/200$, put $\Delta=AB/v$, and
let $1\le q\le\lfloor v\rfloor$ be an integer. For $0<t\le1/2$,
outside a set of $O(H(\Delta+1/q)/t^2)$ integers $x\in[X,X+H)$,
simultaneously for every integer $q\le h\le H$,
\[
 \sup_w |P_\ee(x,h;w)-2^{-|w|}|\ll t\log(2/t).
\]
The exceptional set may depend on the signs. The constants do not.
\end{theorem}

In particular, if $\log(X/H)=o(v)$, any lower cutoff tending to
infinity suffices. Cap it at $\lfloor v\rfloor$ to define $q$ and
take $t=(\Delta+1/q)^{1/3}$ once this is small enough.
For $H=X$ and $q=\lfloor v\rfloor$, taking $t=v^{-1/4}/\log v$
gives error $O(v^{-1/4})$ and exceptional proportion
$O((\log v)^4/\sqrt v)$, hence both are $O(v^{-1/4})$.

\begin{proof}[Proof of Theorem~\ref{typical}]
For a starting position $m$, put
\[
 D_w(m,s)=s(P_\ee(m,s;w)-2^{-|w|}),\qquad
 R(m)=\max_{\substack{1\le k\le q,\,|w|=k\\1\le s\le q}}
                 \frac{|D_w(m,s)|}{kq}.
\]
This statistic lies between zero and one and uses just $2q$ bits.
We first show
\begin{equation}\label{avloc}
  \frac1H\sum_{X\le m<X+2H}R(m)^2\ll\Delta+1/q .
\end{equation}

For $2q$ independent fair bits let $R$ denote the same statistic.
Fix a word of length $k$. Split the $q$ starts into residue classes
modulo $k$. Within each class the word indicators are independent
and the number of trials is at most $2q/k$. If some partial sum
has absolute deviation exceeding $zkq$, then in one class a partial
sum has absolute deviation exceeding $zq$. The maximal Hoeffding
bound and a union bound thus give
\[
 \Pr(R>z)\le\sum_{k=1}^q 2k\,2^k\exp(-kqz^2).
\]
Indeed for centered independent indicators with partial sums $S_j$
the process $\exp(aS_j-ja^2/8)$ is a nonnegative supermartingale
by Hoeffding's lemma. Stopping at the first crossing of $zq$
before or at trial $n$ and optimizing $a>0$ gives the one-sided
bound $\exp(-2z^2q^2/n)$. Apply this also to the negative sums.
For $qz^2\ge2$ the displayed sum is $O(e^{-qz^2})$. Hence
$\E_{\rm fair}\exp(qR^2/2)\ll1$. For any law $P$ of a $2q$-bit
string, Jensen's inequality applied under $P$ to
$\exp(qR^2/2)2^{-2q}/P(\text{string})$ yields
\[
 q\,\E_P R^2\ll 1+2q-\HH(P).
\]

By \eqref{high} some row has entropy at least
$\ell(1-O(\Delta))$. For each offset $0\le a<2q$, use disjoint
$2q$-bit blocks beginning at $a,a+2q,\ldots$ within that row,
omitting incomplete blocks. Their entropy deficits sum to at
most $O(\ell\Delta)$ by subadditivity, allowing one bit per
unused digit. Sum the last expectation bound over the blocks
and all offsets. Each internal start occurs once, so the mean
of $\E R^2$ over the $\ell-2q+1$ internal starts is
$O(1/q+\Delta)$. For each offset the start comparison of
\S\ref{transfer} costs $O(e^{-A}+\ell/H)$ in total variation,
which is absorbed by $1/q$. This proves the estimate on $[X,X+H)$.
Repeat at $X+H$ with length $H$. There $v$ changes by $o(1)$ and
$A$ increases by at most $\log2+o(1)$, so the condition of
Theorem~\ref{main} holds and the new deficit bound is $O(\Delta)$.
This proves \eqref{avloc}.

Call $x$ bad if for some $1\le h\le H$ the average of $R(m)^2$
on $[x,x+h)$ exceeds $t^2$. Choose the leftmost bad start, take one
witnessing interval, discard the bad starts in it and repeat.
These disjoint intervals cover all bad starts and lie in
$[X,X+2H)$. By \eqref{avloc} their total length is
$O(H(\Delta+1/q)/t^2)$.

For every other $x$ we have $R(x)\le t$ and the average of $R$
on each such interval is at most $t$ by Cauchy--Schwarz. For
$h\ge q$ split the interval into an initial piece of length
$a\in\{0,\ldots,q-1\}$, then pieces of length $q$ with a possible
shorter last piece. For each word of length $k\le q$, bound each
piece's absolute deviation by $kq$ times $R$ at its start.
Averaging over $a$ counts each start after the initial piece
exactly once across the $q$ partitions. Therefore
\[
 |D_w(x,h)|\le kq R(x)+k\sum_{m=x}^{x+h-1}R(m)\le2kht .
\]
If $t<1/q$ the asserted exceptional-set bound already permits
all starts to be exceptional. Otherwise $\lceil\log_2(1/t)\rceil
\le q$ and we may truncate longer words to this prefix length,
at model mass at most $t$ and actual mass at most $t+O(t\log(2/t))$. This proves the theorem.
\end{proof}

\paragraph{What follows from global normality alone.}
For a fixed normal binary string, any fixed word $w$, and any
$g(X)\to\infty$ with $g(X)\le X$, one has
\[
 \sup_{g(X)\le h\le X}|P(x,h;w)-2^{-|w|}|\longrightarrow0
 \quad\text{in density over }X\le x<2X.
\]
Here $P$ counts starts in the given string. Indeed, for fixed $q$
put $V(m)=|P(m,q;w)-2^{-|w|}|^2$. Normality gives the limiting
average of $V$ as the variance in fair independent bits, since
$V$ depends on a finite block. That variance is at most
$2|w|/q$ by counting overlapping pairs. As in the covering
argument above, the fraction of $x$ where some forward average
of $V$ of length at most $X$ exceeds $\tau^2$ has limsup at most
$4|w|/(q\tau^2)$. Elsewhere, averaging the $q$ shifts costs
at most $q/g(X)$ in addition to $\tau$. Let $X$ tend to infinity,
then let $q$ grow. The quantitative content of Theorem~\ref{typical}
is the rate, with simultaneous control of the words and constants
uniform over sign assignments.

\section{The shorter interval problem}\label{open}
For fixed $0<\alpha<1$, write
\begin{equation}\label{target}
 h_\alpha(x)=\lceil x\exp(-(\log x)^\alpha)\rceil.
\end{equation}
Does the frequency of every fixed word $w$ on these intervals
tend to $2^{-|w|}$ as $x\to\infty$ for the positive sum?
The growing-word bound in \cite{crt} guarantees $x^{1-o(1)}$ occurrences at this
scale but permits a vanishing proportion. Theorem~\ref{main} does not
reach this scale.
Theorem~\ref{typical} permits exceptional starting positions.
\subsection{Finite check for the positive sum}
In this section $P(x,h;w)$ denotes $P_\ee(x,h;w)$ for all
$\ee_p=1$.
For each of the $262{,}144$ starts $2^{18}\le x<2^{19}$ we counted
overlapping four-bit words in \eqref{target}. The table gives a
maximizer of $|P(x,h;w)-1/16|$ over the starts and all sixteen words.
\begin{center}
\begin{tabular}{rrrrrr}\toprule
$\alpha$ & $x$ & $h$ & $w$ & Count & Absolute error\\ \midrule
$1/4$ & $300925$ & $45708$ & $1111$ & $3136$ & $0.006109$\\
$1/2$ & $282847$ & $8182$ & $1111$ & $634$ & $0.014987$\\
$3/4$ & $355439$ & $413$ & $0000$ & $62$ & $0.087621$\\
\bottomrule\end{tabular}
\end{center}
The script \texttt{windows.py} sieves $\omega$ through $D=2^{20}+80$.
The omitted tail scaled by $2^D$ lies between zero and $D+2$ since
$\omega(n)\le n$. Both endpoints give the same first $2^{20}$ bits.
Window lengths use floating-point evaluation before rounding up.
Counts and comparisons for those lengths use integer arithmetic.
These finite examples cannot decide the all-start limit.

\subsection{What remains open at every start}
The following calculation concerns a specific sampling scheme.
It does not give a lower bound on the actual discrepancy.

\begin{lemma}\label{limit}
Let $0<\rho\le1/2$ and take any fixed family of $M$ distinct
integer labels in $[D,(1+\rho)D]$, $D\ge1$. Sample $n$ uniformly
among the integers of an interval of length $DH$, $H\ge2$.
For each label $d$ and fixed $j$ the probability that
$d(\lfloor n/d\rfloor+j)$ coincides with
$d'(\lfloor n/d'\rfloor+j')$ for some other label and any
integer $j'$ is $O(M(\rho+1/H))$.
\end{lemma}
\begin{proof}
Coincidence requires $d'/\gcd(d,d')$ to divide
$\lfloor n/d\rfloor+j$. Since $\gcd(d,d')\le|d-d'|\le\rho D$,
this modulus is at least $1/\rho$. The quotient ranges over
$O(H)$ consecutive values, each of mass $O(1/H)$. Sum the resulting
bound $O(\rho+1/H)$ over the other labels.
\end{proof}

In a proof of the form used here, $s$ fixes the residues modulo
all labels. Conditional on $s$, the number of possible $n$ is
at most $H+1$ when the conditioning modulus is a common multiple.
Consequently $\HH(Y\mid s)\le\log_2(H+1)$. A lower bound of
$(1-o(1))M\ell$ as in \eqref{high} requires $M\ell=O(\log H)$.

At $H=\lceil X\exp(-L^\alpha)\rceil$ with $0<\alpha<1$
and $\rho=O(H/X)$ this forces $M(\rho+1/H)=o(1)$.
Lemma~\ref{limit} then implies that the expected proportion of
unshared offsets tends to one. In particular this scheme cannot
both have the indicated high joint entropy and compress the
number of distinct offsets to $o(M\ell)$ as in Section~\ref{estimate}.
The argument leaves open methods that do not require both
properties.

\subsection{A sufficient correlation estimate for the positive sum}
We give a sufficient condition for the missing all-start conclusion.
This specifies the number of shifts needed and the multiplicative
functions at those shifts. It is an open input in this argument.

\begin{lemma}\label{reduction}
Fix $0<\alpha<1$, take $h=h_\alpha(x)$, $\lambda_x=\log\log x$
and $K=\lceil\tfrac12\log_2\lambda_x\rceil+b$ for an integer
$b\ge1$. Set $e(t)=\exp(2\pi i t)$. With $S$ the all-positive sum,
for any fixed odd integer $a$,
\[
 \left|
 \left|\frac1h\sum_{m=x}^{x+h-1} e(a2^m S)\right|
 -
 \left|\frac1h\sum_{m=x}^{x+h-1}
       \prod_{j=1}^K e(a\,\omega(m+j)/2^j)\right|
 \right|\ll |a|2^{-b}
\]
for sufficiently large $x$ depending on $\alpha,b$. In particular
it suffices that the second absolute value tend to zero for every
fixed odd $a$ and every sufficiently large fixed $b$.
\end{lemma}
\begin{proof}
Put $z=x^{1/4}$ and $c_x=\sum_{p\le z}1/p$.
For $1\le j\le x$ the mean over $m$ of
$(\sum_{p\le z}(\ind_{p\mid m+j}-1/p))^2$ is
$O(\lambda_x+z^2/h)$. This follows by expanding, using the uniform
residue count with error $O(1/h)$ for each pair of distinct primes
and summing the diagonal variances. Since $h\ge x^{3/4}$
eventually and $m+j\le 3x$, there are at most four prime factors
above $z$. Hence $\E_m|\omega(m+j)-c_x|\ll\sqrt{\lambda_x}$.
Subtract $2^{-K}c_x$ from the tail after $K$ terms. Its mean
absolute remainder is $O(2^{-K}\sqrt{\lambda_x})$ by geometric
summation, using the trivial logarithmic bound beyond $j=x$.
The constant subtracted contributes a common phase. The estimate
follows from $|e(t)-1|\le2\pi|t|$.

Take a limsup at fixed $b$, then send $b$ to infinity. Even
frequencies reduce to odd ones by shifting the averaging interval
by the fixed exponent of two in the frequency, costing $o(1)$.
The Weyl criterion now gives the word frequencies. Trigonometric
polynomials have the required averages and continuous majorants and
minorants of each interval indicator can have arbitrarily small
integral gap.
\end{proof}

The factors in Lemma~\ref{reduction} are bounded multiplicative
functions of their respective arguments. The first is
$(-1)^{\omega(m+1)}$. The number of factors grows, and a theorem
for a fixed number of shifts would need additional uniformity.

\subsection*{Scope of the comparison}
Ringer's Theorem~7.3 \cite{R} gives binary normality, including
the case of fixed prime signs. His Appendix F.1 supplies a precedent
for counting common offsets, and F.8 applies the entropy argument
to additive functions. His rate theorems F.19 and F.27 concern
a multiplicative class under their respective base assumptions.
The additive function $\omega$ lies outside that class. It is
possible that related rates can also be extracted from the earlier
additive proof.

The distinction between finding a word and measuring its frequency
also arises for general reciprocal Mersenne subsums. The carry
calculus in \cite{carry} and the selected-divisor tests in
\cite{selected} concern a prescribed target. The cylinder counts
in \cite{count} average over rational targets at finite depth. In
the present problem the number is fixed, and we average over
positions in its binary expansion.

For the prime indices $\sum_p1/p$ diverges, so the
summability hypothesis in \cite{digits} is unavailable. The points
of comparison here are the uniform window estimate and the simultaneous
bounds with a quantified exceptional set. We make no priority claim
for normality.

\appendix
\section{A first-moment proof for periodic prime weights}\label{periodic}
In this appendix only, allow a general base and replace $F$ by the
weighted function below. No density condition on the active primes is needed.

\begin{theorem}[twinheterodox {\cite[Theorem~3]{base}}]
Let $b\ge2$ and $D\ge1$ be integers. For each prime $p$, let $c_p$ be
an integer-valued $D$-periodic function, uniformly bounded over $p$ and its argument.
Set
\[
 P=\{p:c_p\not\equiv0\},\qquad F(n)=\sum_{p\mid n}c_p(n).
\]
Then $\sum_{n\ge1}F(n)b^{-n}$ is rational if and only if $P$ is finite.
\end{theorem}

Taking $b=2$, $D=1$ and $c_p\equiv\varepsilon_p$ gives the irrationality
of $S_\varepsilon$ directly, since the geometric expansions converge
absolutely.
The proof below uses the integer tails of \cite[\S5]{TT} and the
four-direction array and common progression of \cite[Lemma~4 and \S4]{base}.
The prescribed-residue comparison comes from \cite[\S2]{sparse} and
\cite[\S2]{base}. Prescribing a signed contribution close to a half-integer
also occurs in \cite[\S\S2--3]{pairs} for primes and semiprimes.

The proof in \cite{base} splits according to convergence of $\sum_{p\in P}1/p$
and uses second and fourth moments in the divergent case. Here we include
a consecutive block of the active primes in the modulus, even those whose
residues we leave unchanged. This removes a whole interval from the error
estimate.

\subsection*{A bound independent of the gaps between active primes}
\begin{lemma}
Suppose $P$ is infinite. Let $Z\ge3$ and $1\le W_0\le Z$ be integers. Let $\mathcal B$ be the
first $B\ge1$ members of $P$ exceeding $Z$, and put
\[
 Y=\max\mathcal B,\qquad W=W_0\prod_{p\in\mathcal B}p.
\]
Choose $n=n_0+wW$, where $0\le n_0<W$ and $w$ is uniform on
$\{1,\ldots,W\}$. For any integer $s$ with $0\le s\le jW$, $j\ge1$,
\[
 \mathbb E\#\{p\in P:p\nmid W,\ p\mid n+s\}
 \ll 1+\log\log Z+\log(B+1)+\log(1+j).
\]
\end{lemma}
\begin{proof}
For $p\nmid W$, the probability of divisibility is at most $1/p+1/W$.
The errors $1/W$ for $p\le W$ sum to at most one. All active primes
in $(Z,Y]$ divide $W$. By Mertens' reciprocal-prime estimate the
remaining reciprocal sum up to $W$ is bounded by
\[
 \sum_{p\le Z}\frac1p+\sum_{Y<p\le W}\frac1p
 \le \log\log Z+\log\!\left(\frac{\log W}{\log Y}\right)+O(1).
\]
Since $Y\le W\le Y^{B+1}$, the second logarithm is at most $\log(B+1)$.
The number of prime factors above $W$ is at most
$\log(n+s)/\log W\le 2+\log(2+j)/\log W$, since $n+s\le W^2+(1+j)W$.
\end{proof}

\subsection*{Proof of the criterion}
If $P$ is finite then $F$ is periodic, so its series is rational.
Suppose instead that $P$ is infinite and the series rational. Multiply
all weights by a common positive integer to make the sum integral.
Write $C\ge1$ for an integer bound on the resulting weights. For each
nonnegative multiple $m$ of $D$, subtracting the finite prefix after
multiplication by $b^m$ gives
\[
 T(m)=\sum_{j\ge1}b^{-j}F(m+j)
     =\sum_{j\ge1}b^{-j}\sum_{p\mid m+j}c_p(j)\in\mathbb Z .
\]
All these series converge absolutely since $|F(n)|\le C\log_2 n$.

\paragraph{Cancel the first $K$ depths.}
Let $g$ tend to infinity through positive integers and put
$K=4g$, $J=2K+D$. We use a fixed radix in the construction of
\cite[Lemma~4]{base}, since only the row at the origin needs to be isolated.

For $0\le a<g$ take the four vectors
$16^a t_i(1,4a+i)$, $1\le i\le4$, with $(t_1,t_2,t_3,t_4)=(2,3,8,1)$.
Give each subset sum sign $(-1)^{\#\text{chosen}}$ and combine coincident
points. In each block vectors 1 and 4 add to vector 2, cancelling those
two choices with or without vector 3. The surviving first digits are
$0,1,2,4,5,6$ and those digits plus 8. Radix 16 thus gives $R=12^g$
points $(u,v_u)$ with distinct $0\le u<16^g$, $0\le v_u\le Ku$ and signs
$\sigma_u=\pm1$, including the origin with sign $+1$. Toggling the vector
of slope $j$ gives
$\sum_{u:ju-v_u=t}\sigma_u=0$ for each $j\le K$, $j\ge1$, and every $t$.

Put $A=D(16^g+J)!$, $d_u=1+Au$, $e_u=Av_u$ and
$s_u(j)=jd_u-e_u$. The $d_u$ are coprime to $D$ and pairwise coprime.
Indeed a common prime factor of two labels would divide the difference
of their indices and hence $A$. Their prime factors exceed $J$.
Prescribe $n=0\bmod D$ and $n=e_u\bmod d_u^2$ for each $u$.
For sufficiently large $n$, $m_u=(n-e_u)/d_u$ is divisible by $D$ and $d_u$. For $1\le j\le J$,
\[
 F(m_u+j)=F(n+s_u(j))-\sum_{p\mid d_u}c_p(j).
\]
Indeed $n+s_u(j)=d_u(m_u+j)$ and both arguments are $j\bmod D$.
No prime dividing $d_u$ divides $m_u+j$, since it divides $m_u$ and exceeds $J$.
In $\sum_u\sigma_u T(m_u)$ the subtracted terms are fixed, and the
first terms cancel for $j\le K$. For $K<j\le J$, $s_0(j)=j$, whereas
$s_u(j)>J$ for $u>0$ since $ju-v_u\ge u$. In particular every depth
on the origin row in this range is isolated.

\paragraph{Prescribe the two residues.}
Let
\[
 W_0=D\prod_u d_u^2,\qquad
 Z=1+W_0+\max_u(d_u+e_u)+\max_{u,\,1\le j\le J}|s_u(j)|.
\]
We have $\log\log Z=O_D(K)$, since $\log A\le\exp(O_D(K))$ and
there are $12^g$ labels with $u<16^g$. Apply the lemma with
$B=2CD b^{K+D}$. Each of these $B$ active primes has a nonzero
value at some $K<h\le K+D$. At least $b^{K+D}$ share one pair
$(h,c_p(h))=(h,a)$ with $a\ne0$, by the pigeonhole principle.

Choose $M=\lfloor b^h/(2|a|)\rfloor$ of those primes. In the first
progression prescribe $n\equiv0$ at every prime of $\mathcal B$. In the second
switch exactly the chosen $M$ residues to $-h$. Together with the
conditions modulo $W_0$, each prescription defines one class modulo $W$
by the Chinese remainder theorem. All sampled $n$ exceed $Z$, so all
$m_u$ are positive. For $K<j\le J$ the shifts lie in $(0,Z)$. Hence the
switched primes contribute only at $(u,j)=(0,h)$ in the second progression
and nowhere in the first. The change in their contribution to the
truncated signed sum is $Ma b^{-h}$. The contribution of primes dividing $W_0$ is fixed at \emph{every}
depth. For $p\mid W_0$ with $p\nmid d_u$, the congruence
$d_um_u=n-e_u$ fixes $m_u\bmod p$. For $p\mid d_u$ we have
$m_u\equiv0\bmod p$. In either case the weight is $c_p(j)$.

\paragraph{Control all later depths.}
For progression $\delta=0,1$ we thus have
\[
 \sum_u\sigma_u T(m_u)=\beta_g+\delta Ma b^{-h}+E_\delta(n).
\]
Here $\beta_g$ is common to both progressions. The error consists only of
primes outside $W$ at depths $j>K$ and primes of $\mathcal B$ at depths $j>J$.

For $p\nmid W$ we have $p\mid m_u+j$ exactly when $p\mid n+s_u(j)$.
For every $j>K$, even beyond $J$, we have $0<s_u(j)\le jd_u\le jW$.
The lemma therefore bounds the mean absolute contribution from primes
outside $W$ to the signed sum after depth $K$ by
\[
 O_{b,C,D}\!\left(R \sum_{j>K} b^{-j}\big(K+\log(1+j)\big)\right)
 =O_{b,C,D}(R K b^{-K}).
\]
Here $\log(B+1)=O_{b,C,D}(K)$. For primes in $\mathcal B$ beyond
depth $J$, the absolute contribution is at most
$CRB b^{-J}/(b-1)=O_{b,C,D}(R b^{-K})$ by $J=2K+D$.
Neither bound involves the size of $Y$. Both tend to zero by the
twelve-tail estimate of \cite[p.~2 and \S5]{base},
\[
 R b^{-K}\le (12/16)^g .
\]

In each progression choose a sample whose absolute error is at most
the mean absolute error. Subtract the first integral signed sum from
the second. The result is an integer of the form $Ma b^{-h}+o(1)$.
Since $0\le 1/2-M|a|b^{-h}< C b^{-K}$, its absolute value tends
to $1/2$, a contradiction. This proves the criterion.

\paragraph{Powers of one base.}
For a nonempty finite set $I$ of positive integers and uniformly bounded
integer weights $a_{j,p}$, take $D=\operatorname{lcm}(I)$. For $p\nmid D$
put $c_p(r)=\sum_{j\in I,\,j\mid r}a_{j,p}$ and set $c_p=0$ for $p\mid D$.
Expanding geometrically shows that $\sum_{j\in I,p}a_{j,p}/(b^{jp}-1)$
differs from the series in the theorem by a rational number. In each
nonzero column with $p\nmid D$, its least nonzero index $j$ gives
$c_p(j)=a_{j,p}\ne0$. This recovers \cite[Theorem~1]{base}.

\section{Sparse random changes of prime signs}
This appendix concerns a different constant. Its conclusion does
not imply uniform frequencies on the full intervals \eqref{target}
for the original prime sum. The only random
objects in the main results were devices for counting deterministic
sets. Here we randomize the number itself. As in the frequency estimates, we use
$L=\log X$, $\lambda=\log L$ and $v=\log\lambda$.

\begin{theorem}[All starts after sparse random changes]\label{random}
Fix any initial signs. Independently at prime $p$, with probability
$\rho_p$ replace its sign by a fair independent sign, and otherwise
keep it. Take $\rho_p=1$ for $p\le e^{e^e}$ and
$\rho_p=1/\log\log\log p$ thereafter. Write $\xi$ for the result.
Almost surely the proportion of primes changed tends to zero.
For each fixed $0<\delta<1$, almost surely for all sufficiently
large $X$, all $X\le x<2X$ and $\exp(L^\delta)\le h\le X$,
\[
 \sup_w |P_\xi(x,h;w)-2^{-|w|}|
                \ll \exp(-\delta\lambda/(8v)).
\]
The same full-probability event works for all fixed rational
$\delta\in(0,1)$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{random}]
The change indicators are independent and their expectations tend
to zero. Their first $n$ terms have variance at most $n$. Chebyshev's
inequality and Borel--Cantelli along $n=j^2$, followed by monotonicity
of partial sums between consecutive squares, prove the density assertion.

It suffices initially to work at dyadic $X$ with fixed $\delta$.
We allow $h$ up to $2X$. Write
\[
 R=\lceil 5\log_2 L\rceil,\qquad J=\lceil 2\lambda\rceil,\qquad
 Y=L^8,\qquad Z=h^{1/(1000\lambda)}.
\]
Fix the interval of starts $[x,x+h)$. Use the circle-valued quantity
\[
 T_m=\sum_{j=1}^R2^{-j}\sum_{p\mid m+j}\xi_p\pmod1.
\]
The distance from $\{2^m S_\xi\}$ is $O(L2^{-R})=O(L^{-4})$,
uniformly, by $\omega(m+j)\le\log_2(4X+j)$. Condition on all
random choices outside the band $Y<p\le Z$. All estimates that
follow are uniform in those choices.

\smallskip\noindent
\textit{Supplying a fresh sign.}
Call $m+j$ covered if a prime in the band dividing it was selected
for a fresh toss, regardless of the outcome. For each fixed $j$
the expected uncovered proportion is
\[
 \frac1h\sum_{x\le m<x+h}
 \prod_{\substack{Y<p\le Z\\p\mid m+j}}(1-\rho_p).
\]
Put $a=\sum_{Y<p\le Z}\rho_p/p$. Mertens' estimate gives
$\delta\lambda/(2v)\le a\le 2\lambda$ eventually, since
$\log\log Z\ge\delta\lambda-\log(1000\lambda)$,
$\log\log Y=\log(8\lambda)$ and $\rho_p\ge 1/v$ in the band.
Apply the even Bonferroni upper bound through order
$u=2\lceil50\lambda\rceil$. A set of distinct primes with product
$q$ divides $m+j$ on a proportion $1/q+O(1/h)$ of the interval.
The sum of counting errors is at most $O((1+Z)^u/h)=O(h^{-3/4})$.
Completing the resulting product costs at most
$\sum_{i>u}a^i/i!\ll e^{-10\lambda}$, by $i!\ge(i/e)^i$.
Hence the expected uncovered proportion is at most
\[
 \prod_{Y<p\le Z}(1-\rho_p/p)+O(e^{-10\lambda}+h^{-3/4})
 \ll \exp(-\delta\lambda/(2v)).
\]

\smallskip\noindent
\textit{A translated grid at one start.}
The expected fraction of starts with a failure of coverage at some
$j=2,\ldots,J+1$ is $O(J\exp(-\delta\lambda/(2v)))$.
Fix the selection indicators. At any fully covered start choose one
selected prime per required site, by the least-prime rule. They are
distinct and each divides just one of $m+1,\dots,m+R$, since $Y>R$.
Condition on the remaining signs for this start alone. Changing the
chosen sign at $j$ from minus to plus adds $2^{1-j}$ to $T_m$.
The $J$ fair choices therefore give a uniform translated grid of
mesh $2^{-J}$. For every interval on the circle the conditional mean
of the empirical mass, given only the choices outside the band,
differs from length by at most
\[
 2^{-J}+O(J\exp(-\delta\lambda/(2v))).
\]
This step uses linearity of expectation even when distinct starts
use the same prime.

\smallskip\noindent
\textit{Concentration over the prime choices.}
For a fixed test interval, changing all the randomness at one prime
$p$ changes its empirical mass by at most
$c_p=R(1/p+1/h)\le2R/p$. Thus $\sum c_p^2\ll R^2/Y$.
Revealing the independent choices one prime at a time gives a
martingale whose increments have absolute value at most $c_p$.
The probability of deviation by more than $L^{-1}$ from the
conditional mean is at most
\[
 2\exp(-cL^{-2}Y/R^2)\le 2\exp(-L^4)
\]
for large $X$. Indeed, a centered increment bounded by $c_p$ has
conditional exponential moment at parameter $t$ at most
$\cosh(tc_p)\le \exp(t^2c_p^2/2)$ by convexity. Multiply the
bounds and optimize the exponential Markov inequality for both signs.
The probability bound survives removal of the conditioning.

Take the union over $O(X^2)$ choices of $x,h$ and the $O(2^{2J})$
arcs with endpoints on the grid of mesh $2^{-J}$. The failure
probabilities are summable over dyadic $X$. Almost surely,
eventually all these estimates hold at once. Enclosing and shrinking
any arc by grid arcs, also allowing for the truncation error, gives
uniform discrepancy
\[
 \ll J\exp(-\delta\lambda/(2v))+2^{-J}+L^{-1}+L^{-4}
 \ll \exp(-\delta\lambda/(4v)).
\]
For arbitrary $X$ choose the dyadic $X'$ with $X'\le x<2X'$.
Then $h\le 2X'$ and $X/2<X'<2X$. Apply the dyadic result
at $X'$ with parameter $3\delta/4$, since
$h\ge\exp((\log X')^{3\delta/4})$ eventually. The ratio of
$\lambda/v$ at the two scales tends to one, giving the claimed
bound. Countable intersection handles all rational parameters
simultaneously.
\end{proof}

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}